\documentclass[11pt]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Sset}{\mathcal S}
\newcommand{\parity}{\operatorname{par}}
\title[Ordered active ancestry in the Kolakoski sequence]{Ordered Active Ancestry and Exponential Coalescence in the Classical Kolakoski Sequence}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\begin{document}
\begin{abstract}
We study a specified class of marked sites of the classical Kolakoski sequence, consisting of selected even ones and odd singleton continuations. The ordinary run-owner map does not preserve this class. We construct an explicit local reassignment that preserves it, is nondecreasing and is onto the marked tail. Outside a finite initial region its displacement from the ordinary parent is at most five; as long as the ancestor path stays outside that region, the displacement of its iterates from the ordinary inverse iterates is bounded by \(28\). The resulting ancestor fibres are contiguous. For every fixed distance bound \(M\), the number of distinct marked pairs in an arbitrary interval \(I\) whose separation is at most \(M\) and whose ancestors remain distinct after \(k\) synchronized steps is at most
\[
 (M+1)^2\alpha^{-k}|I|+O_{M,k}(1),\qquad
 \alpha=18749/12500 .
\]
The additive constant is uniform over the location and length of \(I\). The local assertions follow from a complete finite calculation on coherent expansions of smooth words, rather than from a long-prefix test or a new independence assumption about phases. A bounded-distance contact at a fixed offset between expansion levels can also be aligned. These results concern the geometry of the initialized hierarchy; they do not imply cancellation or convergence of letter frequencies.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Run-length structure and the density problem}

The classical Kolakoski word \(K=122112122122\cdots\) starts with \(1\) and agrees with the sequence of lengths of its maximal constant runs. It belongs to the theory of exponent trajectories developed by Oldenburger \cite{oldenburger} and was rediscovered in Kolakoski's Problem 5304 \cite{kolakoski}; see also Nilsson's historical account \cite[Section 1]{nilsson}. Keane's question asks whether the limiting frequency of the letter one exists and equals \(1/2\) \cite[p.~50]{keane}, as recorded explicitly by Chv\'atal \cite[Section 0]{chvatal}. This paper addresses a different aspect of the same sequence: the geometry of marked vertices across its actual run-length levels.

Index letters from zero and write
\[
 B(n)=\sum_{0\le i<n}K_i,
 \qquad A(v)=\max\{i:B(i)\le v\}.
\]
Thus \(A(v)\) is the ordinary parent of position \(v\), and \(B\) sends every interval of parent indices to its contiguous descendant interval. We call one literal run expansion a clock step. The ordinary hierarchy is not new. In his graph approach to letter frequencies, Chv\'atal \cite[Section 1]{chvatal} aligns successive derivative rows at run endpoints and uses columns of full height as graph states. Nilsson's ordinary run tree \cite[Section 2 and Figure 1]{nilsson} links each site to the run length that generated it; his in-order traversal gives a space-efficient algorithm. The later graph and transducer treatment \cite[Sections 2--3]{nilssonfrequency}, extending the finite-level density estimates, makes use of the same run structure. Related boundary-sum and parity identities for the signed discrepancy were studied by Hammam \cite[Sections 2--3]{hammam}. These are antecedents for the indexing and iteration used here, not an assertion that the ordinary hierarchy is a new object.

There are important earlier constructions in which ordinary expansion is augmented by local information. Steacy \cite[Sections 3--4]{steacy} parses the sequence into a finite alphabet of fourteen blocks, and uses local boundary adjustments when passing to an overstring. Della Corte \cite[Definition 4 and Remark 1]{dellacorte} distinguishes the expansion of an occurrence in the initialized sequence from the expansion of its underlying word: the actual starting parity matters. His regularity and normality of subrows (Definition 5) record the length parities of successive expansions, with applications to recurrence and conditional density results. Our rule likewise keeps the actual expansion context, but acts on individual marked positions rather than replacing an ordinary block decomposition by a new block substitution.

The distinction between the initialized sequence and its ambient language is essential. Dekking \cite[pp.~31-03--31-04]{dekking} formulated the smooth-word approach in terms of finite derivatives and established relations between recurrence, mirror invariance and admissibility of all smooth words (Propositions 1--2). See Cassaigne and Henry \cite[Sections 1.2--1.3]{cassaigne} for the modern language formulation. Their work relates this language to all smooth sequences, not necessarily to the factors of this single initialized word. Mitchell, Walton and Whittaker \cite[Theorem A and Sections 2.3--2.4]{mitchell} establish chain mixing for the full smooth shift and describe its staggered substitutions. These results do not identify the full ambient language with the language of our initialized sequence. In particular, our use of smooth words as possible local source rows does not assume such identification or any form of actual recurrence.

\subsection{The discrepancy program and the marked-site question}

Our earlier results on this initialized sequence distinguish local discrepancy from mere limiting frequency. Theorems 1 and 2 of \cite{liudiscrepancy} show that for every discrepancy threshold a finite length bound (depending on the threshold) suffices to find interval witnesses at a set of starts of positive lower density, and that logarithmic rectangular interval moments diverge. In particular the bounded-length matching corollary there forces a positive density of unmatched positions for a fixed distance bound. That result uses ordinary ancestor records. It motivates a geometric question: what can be said about the histories of nearby positions when both endpoints are required to lie in a constrained marked class?

There are two complementary multiscale results. In \cite[Theorems 5.1 and 6.1]{liucuts} we construct a single pair of cut-optimal infinite matchings in two signed inventories attached to successive run-length scales and determine the optimal unshared-crossing defect up to bounded error. This controls shared crossing capacity, not the genealogy of the endpoints. In \cite[Theorems 3.1, 4.1 and 5.1]{liueigen} we realize positive count-eigenlaws in the convex tail of genuine prefix laws, obtain a necessary conditional-energy bound on each noncentral eigenlaw, and prove a multiscale Bessel inequality for rank-alternating tests on ordinary ancestor intervals. These tests use ordinary complete cells with selected ancestor label two. The marked-site genealogy considered here is a different construction: its vertices form a specified subset and its parent need not be the ordinary owner. None of these earlier estimates is a premise of the present proof.

Restricting the ordinary tree to that specified subset presents an elementary but consequential obstruction: a marked child can have an unmarked ordinary parent. Replacing such a parent by a nearby marked site can destroy order or leave some marked parents without children. Closure, order and availability of children must therefore hold for the \emph{same} reassignment rule.

Our class consists of selected even sites carrying a one and certain odd singleton continuations. We use a known parity selector for double \(22\) runs, credited explicitly at \eqref{eq:J}. The contribution is the local parent rule on the entire specified class, together with its simultaneous closure, nondecreasing order and surjectivity on the tail (Theorem~\ref{thm:ordered}). A bounded displacement estimate transfers ordinary run contraction to this corrected genealogy. Ordered fibres allow each separation of nearby points to be charged to an earlier cut, yielding an exponential bound (Theorem~\ref{thm:escape}), including bounded-distance comparisons at fixed offsets between levels (Corollary~\ref{cor:offset}). The resulting control is geometrical; it is not a bound on signed discrepancy or an alternative deduction of the preceding matching or energy theorems.

\section{The marked sites and the backward rule}\label{sec:rule}

All letters and neighbours below are actual positions of \(K\). We work away from a fixed finite initial region so that predecessor and neighbour positions exist. Section~\ref{sec:proof} specifies a monotone finite extension for statements involving iterates; it leaves the verified tail rule unchanged.

Write \(E(v)\) when \(v\) is even and \(K_v=1\), and \(O(v)\) when \(v\) is odd and \(K_v=2\). A one is a \emph{singleton} if both neighbours carry a two. Likewise a singleton two has both neighbours carrying a one. A site \(v\) with \(E(v)\) is \emph{native} when it is in a double \(11\). Write \(s(v)\) for its unique one-neighbour, and
\[
 w(v)=2v-s(v)
\]
for its exterior neighbour. Since there are no triple runs, \(w(v)\) satisfies \(O(w(v))\). The native birth is classified as exterior-old if \(w(v)\) belongs to a double \(22\), and as exterior-singleton otherwise.

\begin{definition}[Active sites]\label{def:active}
An even one is active if it is nonnative, or has exterior-old native birth, or is native and \(B(v)\) is even. The marked set \(\Sset\) consists of all active even ones together with the odd singleton ones \(y\) satisfying
\[
 B(y)\equiv 1\pmod2,\qquad
 A(y)\text{ is an active even one},\qquad B(A(y))=y.
\]
\end{definition}

For an even one the next run is a singleton one at \(B(v)\). Thus the even-one continuation persists exactly when \(B(v)\) is even. A native even one with exterior-singleton birth and odd \(B(v)\) is inactive. The added odd sites synchronize the continued genealogy with a later clock. In particular they are not extra copies of physical letters.

For an odd two \(a\), its image is a double \(22\). Define
\begin{equation}\label{eq:J}
 J(a)=B(a)+1-(B(a)\bmod2).
\end{equation}
This selects the unique odd two descendant in zero-based coordinates. In one-based coordinates the same selector follows the even site of a double \(22\), as in Paglino's fixed public note \cite{evenpath}. We use this existing selector only to test the two parities of \(B(a)\) and \(B(J(a))\) in the native-birth calculation; the reassignment of all active sites is the separate rule below.

\begin{definition}[Local reassignment]\label{def:pi}
For \(v\in\Sset\) set \(X=A(v)\). Define \(\pi(v)\) by the following rules.
\begin{enumerate}
\item If \(v\) is an odd singleton or a nonnative even one, put \(\pi(v)=X\).
\item Suppose \(v\) is native with exterior-old birth. Set \(a=A(X)\).
  \begin{enumerate}
  \item If there is an even one \(z\in\{a-1,a+1\}\) with \(B(z)\) even, put \(\pi(v)=B(z)\).
  \item Otherwise put \(a_0=A(a)\), \(x_0=B(a_0)+(B(a_0)\bmod2)\), and
  \[
    \pi(v)=B(x_0)+(B(x_0)\bmod2).
  \]
  \end{enumerate}
\item Suppose \(v\) is native with exterior-singleton birth. Put \(Y=A(w(v))\).
  \begin{enumerate}
  \item If \(Y\) belongs to a double \(11\), take its even one-neighbour for \(\pi(v)\).
  \item Otherwise put \(z=A(Y)\). If \(z\) is native and its exterior neighbour \(w(z)\) is a singleton, put
  \[
   e=2w(z)-z,\qquad \pi(v)=B(e).
  \]
  \item In the remaining case put \(\pi(v)=Y\).
  \end{enumerate}
\end{enumerate}
\end{definition}

The choice in rule 2(a) is unique on the stated domain. All the required local type assertions in the three rules will be proved below. In particular, the prescriptions do not choose independently between hypothetical ancestors: every evaluation uses the actual run boundaries of the same word.

\begin{theorem}[Ordered synchronized ancestry]\label{thm:ordered}
The map in Definition~\ref{def:pi} is well defined outside a fixed finite initial region, has values in \(\Sset\), and is nondecreasing. Its image contains all sufficiently late members of \(\Sset\). At every sufficiently late site in its domain,
\begin{equation}\label{eq:local}
  |\pi(v)-A(v)|\le5 .
\end{equation}
Moreover, while the ancestor path stays outside the initial region,
\begin{equation}\label{eq:iter}
  |\pi^k(v)-A^k(v)|\le28 \qquad(k\ge0).
\end{equation}
All iterated fibres are contiguous in the order of \(\Sset\), and every sufficiently late cut between adjacent marked sites has a unique inherited cut in the next row.
\end{theorem}

\section{The finite local verification}\label{sec:proof}

We use the standard finite smooth language on \(\{1,2\}\): retain complete interior run lengths, delete a boundary run if its length is one, and reject any run of length greater than two. If a sole singleton occurs, delete it once. Iterate this finite derivative to the empty word. Each derivative of a factor is a factor of the derivative of the containing word, because a retained boundary double is already a whole run. Each nonempty differentiable word strictly shortens. Consequently every factor of \(K\) is smooth, and the set of all smooth words of any fixed length can be generated by successive one-letter extensions, checking derivatives at each extension. This finite differentiation convention goes back to Dekking \cite[p.~31-03]{dekking}; see \cite{cassaigne,mitchell} for modern treatments. The enumeration concerns the ambient language. Its counting function has been studied since Weakley \cite{weakley}; in \cite[Theorem 1.1]{liusmooth} we obtained a near-critical upper bound for its complexity by complementary averaging of primitive lengths. That work also uses the same finite derivative in Section~1 and gives run-cascade phase updates in Section~5.1. Here the needed object is instead a complete finite set of length-33 sources together with their coherent literal expansions: no complexity estimate or averaging of complementary phases is used.

A marked subset must not itself be treated as a smooth word. For comparison, \cite[Theorems 2.1--2.2]{liudecimation} gives sharp finite constraints and edit obstructions for the parity subsequences of a smooth source. That sampling operation is different from our marking of positions in the full hierarchy. Here and in the finite calculation below a source row is a word of consecutive run lengths, an actual occurrence in the case of the initialized hierarchy, not a decimated word or a collection of independent site states. For any finite word \(W=x_0\cdots x_{m-1}\) of positive integers in \(\{1,2\}\) and a bit \(b\), let
\[
 \mathcal E_b(W)=(1+b)^{x_0}(2-b)^{x_1}(1+b)^{x_2}\cdots
\]
be its alternating literal expansion. The superscript here denotes a constant run. For that single expansion the boundary map is the prefix sum of \(W\), and the inverse at a child site is its run index. Given a smooth word \(W_0\) of length \(33\) and bits \(r_0,\ldots,r_4\), put
\begin{equation}\label{eq:tower}
 W_{h+1}=\mathcal E_{r_h}(W_h),\quad
 B_h(i)=\sum_{j<i}(W_h)_j,\quad
 A_{h+1}(x)=\max\{i:B_h(i)\le x\}
 \quad (0\le h<4).
\end{equation}
Here \(A_{h+1}\) is defined only at sites of \(W_{h+1}\). The parity of a site \(x\) in row \(h\) is \((r_h+x)\bmod2\). In particular the parity of a site at the end of a run uses its own row's bit, rather than a new freely chosen bit. Every genuine tower of four literal expansions of a length-\(33\) factor occurs in this necessary enumeration, with its actual left-boundary parities. Not every enumerated tower is required to occur in \(K\).

For a tower define its two test intervals
\[
 I_3=[B_2 B_1 B_0(5),B_2 B_1 B_0(28)),\qquad
 I_2^{\circ}=[B_1 B_0(11),B_1 B_0(22)).
\]
Composition is from right to left. The same formulas as in Definitions~\ref{def:active}--\ref{def:pi}, with the indicated row inverse and forward maps, recognize the sites in each row and evaluate the parents of the marked sites in \(I_3\).

\begin{lemma}[Literal certificate]\label{lem:certificate}
In all coherent towers \eqref{eq:tower} of length-\(33\) smooth words and five bits, the following statements hold.
\begin{enumerate}
\item The rule for every marked site in \(I_3\) is defined, its result is marked in row 2, and its displacement from \(A_3\) is at most five.
\item As the marked sites of \(I_3\) are traversed in increasing order, the results of the rule are nondecreasing.
\item Every marked site of \(I_2^{\circ}\) is among those results.
\end{enumerate}
\end{lemma}

\begin{proof}
For completeness we specify the entire finite calculation, including the type tests. In the definitions, the row subscript on \(E,O,s,w\) is the row of the corresponding argument. A use of \(B\) or \(A\) changes the row by one in the appropriate direction. Generate all length-\(33\) smooth words by the extension recurrence above and, for each, use all \(2^5\) bit strings in \eqref{eq:tower}. For every site \(v\) in \(I_3\), retain it by Definition~\ref{def:active} in row 3 before evaluating any parent.

The following are the checks imposed in this evaluation. They also give a concise recurrence for reproducing the calculation; failure of any check or access outside a literal row is an error, not a reason to discard a retained site.
\begin{itemize}
\item In rule 1, the ordinary owner \(X\) is an even one and its boundary is \(v\).
\item For a native site the ordinary owner \(X\) is an even two. Write \(a=A(X)\). The exterior-old case holds precisely when \(O(a)\) and
\[
 \parity(B(a))\ne\parity(B(J(a))),
\]
where the parity is evaluated in the row of the displayed site. In rule 2(a) the two candidate neighbours are tested and at most one qualifies. When it exists, \(B(z)\) has odd next boundary. Otherwise the checks are \(O(a_0)\), \(a=J(a_0)\), and the preceding parity change
\(\parity(B(a_0))\ne\parity(B(a))\).
The site \(x_0\) is an even two.
\item In rule 3, \(v\) has even next boundary, \(Y\) is an odd one and \(B(Y)=w(v)\). In 3(a) the selected neighbour is an even one. In 3(b) the owner \(z\) is an even one with \(B(z)=Y\), and the other site \(e\) is an even one with even next boundary. In 3(c) the same owner assertion for \(z\) holds.
\end{itemize}
For each computed parent test membership in row 2 by Definition~\ref{def:active}, record the displacement from the ordinary owner, and compare with the previous computed parent in row-3 order. Count a child for that parent. Finally traverse every site in \(I_2^{\circ}\), test its membership in the marked set independently, and require a positive child count if it is marked.

This gives the following exact integer counts over all towers:
\[
\begin{array}{lr}
\toprule
\text{Source words}&846\\
\text{Word and bit-string towers}&27072\\
\midrule
\text{Retained sites of }I_3&457263\\
\text{Rule 1: even continuations}&175122\\
\text{Rule 1: odd singletons}&48645\\
\text{Rule 2}&116748\\
\text{Rule 3}&116748\\
\text{Strict / equal adjacent parent comparisons}&283684\;/\;146507\\
\text{Marked sites of }I_2^{\circ}\text{ with a child}&145802\\
\text{With 1, 2, 3 children respectively}&77550,63599,4653\\
\text{Largest displacement from }A_3&4\\
\text{Failed checks (including collar and membership)}&0\\
\bottomrule
\end{array}
\]
These totals follow simply by literal expansion, prefix sums, inverse run indices and the tests just specified. Counting neighbours is confined to the same tower. In particular there is no assumption that phase bits of neighbouring sites, or their later runs, can be chosen separately. All retained sites pass every test, which establishes the three assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordered}]
The finite lemma transfers to every sufficiently late actual site \(v\): take the actual factor of length \(33\) whose site at offset five is \(A^3(v)\), and use its actual coherent tower in \eqref{eq:tower}. The site \(v\) belongs to \(I_3\). For every actual pair \(v<v'\) with \(v'-v\le22\), the same choice includes both sites. Indeed \(A\) is nondecreasing and \(1\)-Lipschitz on integer sites, so \(A^3(v')\) is at most \(22\) sites after \(A^3(v)\); its offset is at most \(27\). Both true sites and all local coordinates of their computations therefore occur in the same test interval. Lemma~\ref{lem:certificate} proves well-definedness, membership, \eqref{eq:local}, and the required comparison for all these pairs. The stated finite collars are legitimate since all ancestors of a site tend to infinity for any fixed number of inverse clocks as the site tends to infinity.

For a pair with \(v'-v\ge23\), run lengths at most two give
\[
 A(v')-A(v)\ge (v'-v-1)/2\ge11 .
\]
The two displacement errors in \eqref{eq:local} have total at most ten, so \(\pi(v')>\pi(v)\). This proves nondecreasing order without restricting the raw separation. To prove the onto assertion, let \(u\) be a sufficiently late marked site and take the length-\(33\) factor having \(A^2(u)\) at offset sixteen. Then \(u\in I_2^{\circ}\). Lemma~\ref{lem:certificate} supplies a genuine child in the next row. This is a proof of onto-ness on the full tail, not just a check of a long prefix.

For the initial region, one may retain the actual marked sites where the displayed definitions are meaningful and extend the map monotonically on a finite set of earliest sites by sending them to the least marked site. The original formula is used unchanged at every sufficiently late site. This extension does not affect any claimed tail property. We use it to speak of all iterates; estimates for paths entering this collar have a separate bounded error at each fixed depth.

To prove \eqref{eq:iter}, write \(x<y\), \(i=A(x)\), \(j=A(y)\). Since \(K\) has no \(111\), the sum of any \(j-i\) letters is at least \(j-i+\lfloor(j-i)/3\rfloor\). Moreover \(x\le B(i)+1\) and \(y\ge B(j)\). Hence
\begin{equation}\label{eq:A}
 |A(y)-A(x)|\le \tfrac34|y-x|+2 .
\end{equation}
Starting with displacement zero, the next displacement satisfies \(R_{k+1}\le5+2+\frac34R_k\). Thus all the displacements are at most \(28\) until a path enters the initial region. The same bound also shows that the true parent index is strictly smaller for all sufficiently late sites.

Finally the preimage of an initial segment under a nondecreasing map is an initial segment. Iterated preimages have the same property. For any two consecutive sufficiently late marked sites, both fibres are nonempty by onto-ness, so the last point of the first fibre and the first point of the second fibre determine precisely one intervening cut. This proves the fibre and cut assertions.
\end{proof}

\section{Exponential coalescence at ordinary cuts}\label{sec:escape}

Let \(|I|\) denote the raw length of an integer interval \(I=[a,b)\). The uniform smooth-word bound in Cassaigne and Henry \cite[Proposition 5.1]{cassaigne} records the depth-based frequency estimates of Rao \cite{rao} and Nilsson \cite[Section 3.3]{nilssonfrequency}. With complement symmetry, that uniform bound implies that
\begin{equation}\label{eq:slope}
 B(j)-B(i)\ge\alpha(j-i)-C,qquad
 \alpha=18749/12500,
\end{equation}
for all \(j\ge i\), with a fixed constant \(C\). The bound concerns all sufficiently long finite smooth words, hence all moving factors of \(K\), not just prefixes. The finitely many remaining lengths are absorbed into \(C\). It follows for every fixed \(k\) that the interval of ordinary \(k\)-clock ancestors of the points of \(I\) has length at most
\begin{equation}\label{eq:width}
 \alpha^{-k}|I|+O_k(1).
\end{equation}
For example, apply \eqref{eq:slope} once to the two run owners and account for the two possible boundary partial runs, then iterate. No density limit is required. This is an ordinary index-interval estimate, rather than the finite-derivative length inequality of Dekking \cite[Proposition 3]{dekking}; the additional displacement estimate \eqref{eq:iter} is required to transfer it to the corrected parent map.

\begin{theorem}[Escape from a common cone]\label{thm:escape}
Fix a positive integer \(M\). For any integer interval \(I\) and integer \(k\ge1\), the number of distinct pairs of marked sites \(x<y\) in \(I\) with \(y-x\le M\) and \(\pi^k(x)\ne\pi^k(y)\) is at most
\[
 C_M\alpha^{-k}|I|+O_{M,k}(1).
\]
The constant \(C_M\) may be taken to be \((M+1)^2\); the additive constant does not depend on the location or length of \(I\).
\end{theorem}
\begin{proof}
At a fixed \(k\), the initial sites whose paths enter the finite initial region within \(k\) steps form a finite set, independently of \(I\). This follows from the monotonicity of the map and the fact that \(\pi(v)\to\infty\); alternatively use \eqref{eq:local} away from that region. Each such site belongs to at most \(2M\) pairs, so its contribution is \(O_{M,k}(1)\). Discard these pairs.

Between two surviving sites with different \(k\)-clock ancestors, at least one adjacent marked-site cut separates two different ancestor fibres. Associate the pair with the first such cut between its endpoints. Distinct separating cuts can be injected into distinct earlier marked cuts: for each take the first cut between the ancestors of its two adjacent endpoints. By monotonicity, the intervals of earlier cuts so obtained are disjoint. In view of \eqref{eq:iter}, the earlier cuts used by pairs from \(I\) lie in the ordinary inverse interval of \(I\) enlarged by a fixed collar; its length is bounded by \eqref{eq:width} plus a constant. Thus there are at most \(\alpha^{-k}|I|+O_k(1)\) distinct separating cuts. Each can be spanned by at most \((M+1)^2\) distinct raw pairs of length at most \(M\): both endpoints must lie in its two width-\(M\) collars. The result follows. No independence of the histories of the two endpoints is used.
\end{proof}

\begin{corollary}[Deep escape has zero density]\label{cor:deep}
For any integer-valued function \(k(T)\to\infty\), the number of distinct pairs \(x<y<T\) of marked sites, \(y-x\le M\), whose \(k(T)\)-clock ancestors differ is \(o(T)\). The same holds for tuples of a bounded number of marked sites contained in an interval of fixed bounded width, if each raw tuple is counted at most a fixed number of times.
\end{corollary}
\begin{proof}
Equality of ancestors persists under further applications of the same map. Fix \(k_0\) first. For all sufficiently large \(T\), the count at \(k(T)\) is at most the count at \(k_0\), and Theorem~\ref{thm:escape} bounds the upper limiting density by \(C_M\alpha^{-k_0}\). Let \(k_0\to\infty\). For a tuple, any failure to share an ancestor has a pair witnessing failure, with only a bounded number of possible tuples containing that pair in the stipulated width. This proves the second assertion. In particular, no estimate uniform in the unspecified additive constants at growing \(k\) is used.
\end{proof}

\section{Fixed clock offsets and the scope of the result}

Two marked sites can be compared when one is within a bounded distance of a fixed forward iterate of the other. Aligning them by the corrected backward map reduces the problem to the same single-clock separation estimate.

\begin{corollary}[Alignment of a bounded-offset contact]\label{cor:offset}
Fix a nonnegative integer \(d\) and a positive integer \(L\). Consider distinct pairs of marked sites \((u,v)\) satisfying
\[
 |v-B^d(u)|\le L .
\]
Except for a finite initial region, the aligned pair \((u,\pi^d(v))\) has uniformly bounded raw separation, at most \(L+28\), whenever its path stays outside that region. For contacts with \(u\) in a raw interval \(I\), the number with
\[
 \pi^k(u)\ne\pi^{k+d}(v)
\]
is at most \(C_{L,d}\alpha^{-k}|I|+O_{L,d,k}(1)\), with the same interpretation of finite initial modifications.
\end{corollary}
\begin{proof}
The ordinary inverse is \(1\)-Lipschitz, and \(A^d(B^d(u))=u\), so \(|A^d(v)-u|\le L\). Equation~\eqref{eq:iter} gives the separation bound. For each \(u\), at most \(2L+1\) values of \(v\) can satisfy the stated constraint. Thus the multiplicity of an aligned pair is uniformly bounded; either its endpoints coincide already, or Theorem~\ref{thm:escape} applies to their unordered pair in the fixed enlargement of \(I\). Contacts whose paths encounter the finite initial region within \(d\) clocks have bounded total number. This proves the assertion.
\end{proof}

\section{Conclusion}
The corrected parent rule provides a single ordered genealogy for the marked class. In particular, along any sequence of increasing ancestor depths, the exceptional bounded-distance contacts that have not entered a common fibre have zero density. This conclusion is uniform over position at fixed depth and allows a finite number of fixed clock offsets.

This result isolates a geometric part of joint multiscale accounting: nearby marked positions may be localized in a common contiguous ancestor fibre. It does not control their signed discrepancy within that fibre. In view of the earlier positive-density obstruction to bounded-length opposite-letter matchings \cite{liudiscrepancy} and the joint crossing defect \cite{liucuts}, neither localization nor the rank-alternating energy bound in \cite{liueigen} licenses a claim that all local signed charges cancel. The ordinary letter-frequency problem remains open in this work.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}